\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\DeclareMathOperator{\rt}{root}
\DeclareMathOperator{\rz}{rzero}
\DeclareMathOperator{\rmo}{rmod}
\DeclareMathOperator{\sub}{sub}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\title{Joint distributions of statistics on \texorpdfstring{$\beta(0,1)$}{beta(0,1)}-trees}
\hypersetup{pdftitle={Joint distributions of statistics on beta(0,1)-trees},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 25 December 2026}
\maketitle
\begin{abstract}
The $\beta(0,1)$-trees are labeled plane trees that are in bijection with rooted bicubic planar maps. Claesson, Kitaev, and de Mier conjectured that two pairs of statistics on these trees have the same joint distribution. The first pair consists of the label of the root and the number of zeros on the rightmost path. The second pair consists of the number of moderate nodes on the rightmost path and the number of children of the root. We prove this conjecture with generating functions. We also show that the number of zeros on the rightmost path and the number of children of the root have a symmetric joint distribution, and we give formulas for both generating functions. The two equidistribution results are formalized in Lean~4.
\end{abstract}

\section{Introduction}
A \emph{$\beta(0,1)$-tree} is a rooted plane tree with nonnegative integers as labels of the nodes such that
\begin{itemize}
\item every leaf has the label $0$;
\item the label of the root is one more than the sum of the labels of its children;
\item the label of any other node exceeds the sum of the labels of its children by at most one.
\end{itemize}
The tree with one node is called \emph{trivial}, and its root has the label $0$. These trees were introduced by Cori, Jacquard, and Schaeffer \cite{cjs}. There is a bijection between the $\beta(0,1)$-trees with $n+1$ nodes and the rooted bicubic planar maps with $2n$ vertices, for $n\ge1$.

A node is \emph{excessive} if its label exceeds the sum of the labels of its children, and \emph{moderate} otherwise. The \emph{rightmost path} is the path from the root to the rightmost leaf. For a nontrivial tree $T$ let
\begin{itemize}
\item $\rt(T)$ be the label of the root;
\item $\sub(T)$ be the number of children of the root;
\item $\rz(T)$ be the number of nodes with the label $0$ on the rightmost path;
\item $\rmo(T)$ be the number of moderate nodes on the rightmost path.
\end{itemize}
All four statistics are $0$ for the trivial tree. Claesson, Kitaev, and de Mier \cite{ckm} constructed an involution on the $\beta(0,1)$-trees that exchanges $\rt$ and $\rmo$. At the end of their paper they made the following conjecture and verified it for trees with at most $11$ nodes.

\begin{theorem}[{Conjecture 17 of \cite{ckm}}]\label{thm:main}
For every $n$ the pairs $(\rt,\rz)$ and $(\rmo,\sub)$ have the same joint distribution on the $\beta(0,1)$-trees with $n$ nodes.
\end{theorem}

For example, the number of trees with $4$ nodes, $\rt(T)=i$, and $\rz(T)=j$, for $1\le i,j\le3$, is the entry in row $i$ and column $j$ of the first of the matrices
\[
 \begin{pmatrix}2&3&1\\4&1&0\\1&0&0\end{pmatrix},\qquad \begin{pmatrix}3&3&1\\3&1&0\\1&0&0\end{pmatrix}.
\]
The second matrix gives the numbers of these trees with $\rz(T)=i$ and $\sub(T)=j$. It is symmetric, and this is a general fact.

\begin{theorem}\label{thm:symm}
For every $n$ the pairs $(\rz,\sub)$ and $(\sub,\rz)$ have the same joint distribution on the $\beta(0,1)$-trees with $n$ nodes.
\end{theorem}

We have not found Theorem~\ref{thm:symm} in the literature. The involution of \cite{ckm} does not give Theorem~\ref{thm:main} directly: it exchanges $\rt$ and $\rmo$, but it does not map $\rz$ to $\sub$. The quadruples $(\rt,\rmo,\rz,\sub)$ and $(\rmo,\rt,\sub,\rz)$ do not have the same distribution, not even for $n=3$. We do not know a bijective proof of Theorem~\ref{thm:main} or Theorem~\ref{thm:symm}.

Let $t$ mark the number of edges, and let
\[
 \Phi(x)=\sum_T t^{e(T)}x^{\rt(T)},\qquad M=\Phi(1)=1+t+3t^2+12t^3+56t^4+\cdots.
\]
The sums are over all $\beta(0,1)$-trees, and $e(T)$ is the number of edges of $T$. By the bijection with bicubic maps and Tutte's formula \cite{tutte}, the coefficient of $t^n$ in $M$ is $3\cdot2^{n-1}(2n)!/(n!\,(n+2)!)$ for $n\ge1$. We obtain the following formulas.

\begin{theorem}\label{thm:formula}
We have
\begin{align*}
 \sum_Tt^{e(T)}x^{\rt(T)}y^{\rz(T)}=\sum_Tt^{e(T)}x^{\rmo(T)}y^{\sub(T)}&=1+\frac{y\,(\Phi(x)-1)}{M-y(M-1)},\\
 \sum_Tt^{e(T)}x^{\rz(T)}y^{\sub(T)}&=1+\frac{xy\,(M-1)}{(M-x(M-1))(M-y(M-1))}.
\end{align*}
\end{theorem}

Theorems~\ref{thm:main} and~\ref{thm:symm} follow from these formulas. In \cite{ckm} the statistics are translated to bicubic maps. Let $f_1r_3$, $f_3r_2$, $b$, and $s_1r_3$ be the statistics on bicubic maps defined there. By \cite[Proposition~4]{ckm} they correspond to $\rt$, $\rmo$, $\rz$, and $\sub$.

\begin{corollary}\label{cor:maps}
For every $n\ge1$ the pairs $(f_1r_3,b)$ and $(f_3r_2,s_1r_3)$ have the same joint distribution on the rooted bicubic planar maps with $2n$ vertices, and the joint distribution of $(b,s_1r_3)$ is symmetric.
\end{corollary}

\section{Decomposition}\label{sec:dec}
Let $T$ be a nontrivial $\beta(0,1)$-tree. Let $v$ be the last child of the root, and let $i$ be its label. We delete the edge between the root and $v$. The component of the root becomes a $\beta(0,1)$-tree $U$ if we adjust the label of its root, and the component of $v$ becomes a $\beta(0,1)$-tree $S$ if we adjust the label of $v$. Conversely, $T$ is determined by $U$, $S$, and $i$, and $i$ can be any integer with $0\le i\le\rt(S)$. We have $e(T)=e(U)+e(S)+1$. If $s(U)$ denotes the sum of the labels of the children of the root of $U$, then
\begin{equation}\label{eq:stat}
\begin{aligned}
 \rt(T)&=s(U)+1+i, & \rz(T)&=\rz(S)+[i=0],\\
 \sub(T)&=\sub(U)+1, & \rmo(T)&=\rmo(S)+[\text{$S$ is trivial or $i<\rt(S)$}].
\end{aligned}
\end{equation}
Here $[P]$ is $1$ if $P$ is true, and $0$ otherwise. Since $\rt(U)=s(U)+1$ for nontrivial $U$, we have
\[
 W(x):=\sum_Ut^{e(U)}x^{s(U)+1}=\Phi(x)+x-1.
\]

The first equation in \eqref{eq:stat} and a geometric sum give
\[
 (x-1)(\Phi(x)-1)=tW(x)\sum_St^{e(S)}(x^{\rt(S)+1}-1),
\]
and hence
\begin{equation}\label{eq:phi}
 (x-1)(\Phi(x)-1)=tW(x)\,(x\Phi(x)-M).
\end{equation}

Let
\[
 F(x,y)=\sum_Tt^{e(T)}x^{\rt(T)}y^{\rz(T)},\qquad G(x,y)=\sum_Tt^{e(T)}x^{\rmo(T)}y^{\sub(T)}.
\]

\begin{lemma}\label{lem:F}
We have
\begin{equation}\label{eq:F}
 (x-1)(F(x,y)-1)=tW(x)\bigl((x-1)\,y\,F(1,y)+x\,(F(x,y)-F(1,y))\bigr).
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:stat},
\[
 F(x,y)-1=tW(x)\sum_St^{e(S)}y^{\rz(S)}\Bigl(y+\sum_{i=1}^{\rt(S)}x^i\Bigr).
\]
We multiply by $x-1$ and use $(x-1)\sum_{i=1}^rx^i=x(x^r-1)$, which also holds for $r=0$.
\end{proof}

\begin{lemma}\label{lem:G}
We have
\begin{equation}\label{eq:G}
 M\,(G(x,y)-1)=y\,G(1,y)\,(\Phi(x)-1).
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:stat} we have $G(x,y)-1=t\,y\,G(1,y)\,J(x)$, where the power series $J(x)$ does not depend on $y$. For $y=1$ this gives $G(x,1)-1=t\,M\,J(x)$. The statistics $\rmo$ and $\rt$ have the same distribution \cite[Corollary~12]{ckm}, so $G(x,1)=\Phi(x)$. The equation \eqref{eq:G} follows by elimination of $J(x)$.
\end{proof}

\section{Proofs of the theorems}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
We show first that $G$ satisfies \eqref{eq:F}, that is,
\begin{equation}\label{eq:GF}
 (x-1)(G(x,y)-1)=tW(x)\bigl((x-1)\,y\,G(1,y)+x\,(G(x,y)-G(1,y))\bigr).
\end{equation}
Since $M\ne0$, we can multiply by $M$. If we subtract \eqref{eq:G} for $x=1$ from \eqref{eq:G}, then we obtain
\[
 M\,(G(x,y)-G(1,y))=y\,G(1,y)\,(\Phi(x)-M).
\]
So $M$ times the right side of \eqref{eq:GF} is
\[
 tW(x)\,y\,G(1,y)\,\bigl((x-1)M+x\Phi(x)-xM\bigr)=tW(x)\,y\,G(1,y)\,(x\Phi(x)-M).
\]
By \eqref{eq:phi} this is $y\,G(1,y)\,(x-1)(\Phi(x)-1)$, and by \eqref{eq:G} it is $(x-1)\,M\,(G(x,y)-1)$. This proves \eqref{eq:GF}.

It remains to show that \eqref{eq:F} has only one solution. The factor $t$ on the right side shows that the coefficients of $t^0,\dots,t^n$ in $F(x,y)$ determine the coefficient of $t^{n+1}$ in $(x-1)(F(x,y)-1)$, and hence the coefficient of $t^{n+1}$ in $F(x,y)$, since these coefficients are polynomials in $x$ and $y$. The coefficient of $t^0$ is $1$. Therefore $F(x,y)=G(x,y)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:formula}]
For $x=1$ the equation \eqref{eq:G} gives
\begin{equation}\label{eq:G1}
 G(1,y)=\frac{M}{M-y(M-1)}.
\end{equation}
The denominator is invertible, since its constant term with respect to $t$ is $1$. We insert \eqref{eq:G1} in \eqref{eq:G} and obtain the formula for $F(x,y)=G(x,y)$. Let
\[
 K(x,y)=\sum_Tt^{e(T)}x^{\rz(T)}y^{\sub(T)}.
\]
As in the proof of Lemma~\ref{lem:G}, \eqref{eq:stat} gives $K(x,y)-1=t\,y\,K(1,y)\,L(x)$, where $L(x)$ does not depend on $y$, and hence
\begin{equation}\label{eq:K}
 M\,(K(x,y)-1)=y\,K(1,y)\,(K(x,1)-1).
\end{equation}
We have $K(1,y)=G(1,y)$ and, by Theorem~\ref{thm:main}, $K(x,1)=F(1,x)=G(1,x)$. By \eqref{eq:G1},
\[
 K(x,1)-1=\frac{x(M-1)}{M-x(M-1)},
\]
and the formula for $K(x,y)$ follows. It is symmetric in $x$ and $y$, and this proves Theorem~\ref{thm:symm}.
\end{proof}

We checked the theorems by computer. For $n\le11$ we used a recursion for the numbers of trees with given statistics, and for $n\le7$ a list of all trees that was generated directly from the definition.

\section{The formal proof}
The Lean files are in the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit \texttt{fcdf457aec5ddb59cdcac5d80ce9adcde7cb6ae8}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The main statements are the following, with some symbols written in ASCII.
{\footnotesize
\begin{verbatim}
theorem conjecture17 (n a b : Nat) :
  Nat.card {T : Tree // T.IsBeta /\ T.nodes = n /\ T.root = a /\ T.rzero = b} =
  Nat.card {T : Tree // T.IsBeta /\ T.nodes = n /\ T.rmod = a /\ T.sub = b}

theorem rzero_sub_symm (n a b : Nat) :
  Nat.card {T : Tree // T.IsBeta /\ T.nodes = n /\ T.sub = a /\ T.rzero = b} =
  Nat.card {T : Tree // T.IsBeta /\ T.nodes = n /\ T.rzero = a /\ T.sub = b}
\end{verbatim}
}
The type \texttt{Tree} is defined by the decomposition of Section~\ref{sec:dec}: a tree is trivial, or it is given by $U$, $i$, and $S$. The label of the root is determined by the other labels, so it is not stored. The predicate \texttt{IsBeta} says that $i\le\rt(S)$ holds everywhere in the tree. The equations \eqref{eq:F}, \eqref{eq:G}, \eqref{eq:GF}, and \eqref{eq:K} are \path{F_eq}, \path{G_eq}, \path{G_eq'}, and \path{K_eq}. Equation \eqref{eq:phi} is the case $x=1$ of \path{H_eq}. The formal proof does not use the involution of \cite{ckm}. Instead, the theorem \path{root_rmod} proves that $\rt$ and $\rmo$ have the same distribution with an equation for the pair $(\rmo,\rt)$ and the kernel method. The formulas in Theorem~\ref{thm:formula} and Corollary~\ref{cor:maps} are not part of the formal proof. The file \path{Check/BetaTree.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

We searched for earlier proofs on 25 December 2026 (arXiv, Zenodo, GitHub, and the web, including the full texts of the later papers on $\beta(0,1)$-trees that we found) and did not find any.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}